\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers LIII (CGI 2.0)}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}
\newtheorem{ex}[thm]{Example}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\usepackage{tikz}
\newcommand{\Tern}{\mathbb F_3}
\newcommand{\Prob}{\mathbb P}

\newcommand{\cU}{\mathcal U}
\newcommand{\cN}{\mathcal N}
\newcommand{\pr}{\operatorname{pr}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\imagpart}{\operatorname{Im}}
\newcommand{\one}{\mathbf 1}
\hypersetup{pdftitle={Reflection Tests for Ternary Squares above 43}}
\title[Reflection tests for ternary squares]{Reflection tests for ternary squares above 43}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-third paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
Contraction to two subfields partitions the primes above $43$ in a real
multiquadratic tower into squares. Each square carries a flux in
$\mathbb F_3$. We compare two field involutions which exchange the
same halves and act with opposite signs on the flux. Excluding zero
from a three-coordinate total violates both reflection tests. For
the sign-reversing involution the smallest total variation change
restoring static positivity is $1/27$. We construct two compatible
jump processes whose flux histories pass the sign-reversing test at
every positive height. Both flux generators have spectral gap four
in the chosen time units. Independent choices of descendants
preserve the coarse dynamics but can destroy positivity. Different lifts to
edge variables give different reflection tests for identical flux laws.
\end{abstract}
\maketitle

\section{Two clocks with three positions}\label{sec:nine}

Two clock faces carry the labels $0,1,2$ in clockwise order.
A coupled move sends the left hand one step clockwise and the right
hand one step counterclockwise. Starting from $(0,0)$, the hands
land at $(1,2)$. Read the right dial in the opposite direction and
the same move reads $(1,1)$.

\begin{center}
\begin{tikzpicture}[font=\small,>=stealth]
\foreach \offset/\ang/\captiontext in {0/210/{Ordinary exchange},6.5/-30/{Signed exchange}}{
 \begin{scope}[shift={(\offset,0)}]
 \draw[black!45,dashed] (0,-.84)--(0,.96);
 \foreach \loc/\finish in {-1.34/-30,1.34/\ang}{
  \begin{scope}[shift={(\loc,0)}]
   \draw[ink!50] (0,0) circle (.69);
   \foreach \i/\deg in {0/90,1/-30,2/210}{
    \node[ink,font=\footnotesize] at (\deg:.93) {$\i$};
    \fill[ink] (\deg:.69) circle (1.3pt);
   }
   \draw[ink!50,dashed] (0,0)--(90:.61);
   \draw[sea,very thick,->] (0,0)--(\finish:.63);
   \draw[sea,thick,->] (90:.45) arc[start angle=90,end angle=\finish,radius=.45cm];
   \fill[ink] (0,0) circle (1.8pt);
  \end{scope}
 }
 \node[ink] at (0,-1.08) {\captiontext};
 \end{scope}
}
\end{tikzpicture}
\end{center}

Let $q_0,q_1$ be the two readings in $\Tern$, initially independent
and uniform. Three independent Poisson processes drive the hands.
Each dial has a private process of rate two that adds a uniform
element of $\Tern$. A shared process of rate four adds $(u,-u)$.
Each event draws a fresh independent uniform mark, including zero.
The picture shows the shared mark $u=1$ in the two coordinate systems.

Observe each dial at times $0$ and $t=(\log 2)/2$. Each history has
nine possible values. Align the right history with the left by using
either $q_1$ or $-q_1$ at both times. In the resulting $9\times9$
joint probability matrix, a single eigenvalue changes from $-1/48$
to $1/48$. Section~\ref{sec:arith} realizes the two alignments by
automorphisms of the same number field.

For an involution $\theta$ exchanging two halves, let $X_+$ denote
the observed variables on the positive half. We test
\begin{equation}\label{RP}
 \mathcal R_\theta(F)=
 \E\big[\overline{F(X_+)}F((\theta X)_+)\big]\ge0
 \qquad\text{for all complex }F .
\end{equation}
For finitely many outcomes this says exactly that the joint
probability matrix of $X_+$ and $(\theta X)_+$ is positive
semidefinite. In a path test $X_+$ can include all positive-side
variables at any finite list of times. Conjugation in \eqref{RP}
is applied after choosing the geometric action on the variables.

\begin{prop}\label{prop:nine}
In the two-variable example above, the nine eigenvalues are six
zeros, the two numbers $(7\pm\sqrt{17})/96$ and one further eigenvalue.
The last is $-1/48$ for exchange and $1/48$ for exchange with a sign
change. With $\omega=\exp(2\pi\ii/3)$ the test
$F=\imagpart(\omega^{q_0(t)-q_0(0)})$ gives $-3/32$ and $3/32$, respectively.
\end{prop}
\begin{proof}
A clock that stays silent with probability $b$ contributes a sum with
law $p_b(a)=b\one_{\{a=0\}}+(1-b)/3$. Indeed one uniform summand makes
the sum uniform. Here the two single clocks have silence probability
$1/2$ and the paired clock has probability $1/4$. The joint increment
matrix, in the order $0,1,2$, is
\begin{equation}\label{smallmatrix}
 H_{ab}=\sum_{z\in\Tern}p_{1/4}(z)p_{1/2}(a-z)p_{1/2}(b+z),
 \quad
 H=\frac1{144}
 \begin{pmatrix}34&13&13\\13&10&19\\13&19&10\end{pmatrix}.
\end{equation}
Using initial state and increment as coordinates, each history
matrix is the tensor product of the all-ones matrix of size three
divided by nine and its increment matrix. The sign change swaps
columns $1,2$ of $H$. On $(0,1,-1)$ this negates the eigenvalue
$-1/16$ of $H$. On vectors $(a,b,b)$ both increment matrices act by
$\left(\begin{smallmatrix}34&26\\13&29\end{smallmatrix}\right)/144$.
The nonzero eigenvalue of the first tensor factor is $1/3$.
The sine test has increment vector $(0,\sqrt3/2,-\sqrt3/2)$.
In units of $1/144$, equal nonzero increments have mass $10+10$,
and opposite nonzero increments have mass $19+19$. Ordinary exchange
therefore gives $\tfrac34(20-38)/144=-3/32$. Reversing the right
dial interchanges the two contributions and gives $3/32$.
\end{proof}

One negative value disproves positivity. For the signed exchange,
Section~\ref{sec:paths} proves positivity for entire flux histories by
conditional independence. We use commutative reflection positivity
as in \cite[Definition II.10]{JJ} and \cite[Section 3]{JNO}.

\subsection*{Relation to Papers 44 and 51}
Paper~44 \cite[Sections 1--2]{Hao} assigns three signs to each prime
above $43$ and uses their weighted sum $c(v)$ to select ideal divisors.
The total $Y$ in \eqref{total} equals $c(v)$. We keep the selection
$c(v)\ne0$ and study the uniform law on the selected divisors,
omitting the cubic phase in the sum of Paper~44. The two individual root
flips that reverse all three coordinates now define the two
contractions of each square. The comparison after
Proposition~\ref{choice} shows that the scalar polynomial of
Paper~44 cannot detect the existence of this pair.

Paper~51 \cite[Theorem 1.1 and Section 3.2]{Transfer} proves time
reflection positivity in a strong-coupling $\mathrm{SU}(3)$ lattice
model. Conditioning on a time slice there turns a reflection form
into an expected squared modulus. For spatial reflection here we condition on block clocks and marks,
leaving the two jump locations independent. Theorem~\ref{history}
also treats time reflection by reversibility. The spectral quantities
are distinct. Paper~51 estimates the norm of the one-step transfer
operator off the constant state. Theorem~\ref{gap} computes the
spectral gap of a continuous-time flux generator at prescribed rates.

\section{A square from two contractions}\label{sec:arith}
Let $p_i$ be the $i$th prime. Work in
\[
 K_n=\Q(\sqrt{p_1},\ldots,\sqrt{p_n}),\qquad n=14+h,\qquad h\ge0,
\]
with its full ring of integers. Write $\mathcal P_h$ for the primes
above $43=p_{14}$. For $p$ among these radicands let $\sigma_p$
change only the sign of $\sqrt p$. The rational square classes are
independent, so the sign changes generate the full group of order
$2^n$. Equivalently, one can induct on $n$ using the products of
the previous square roots as a basis of simultaneous eigenvectors.
A square root of a rational in the previous field must be an eigenvector
for every automorphism, and its square class is then a product of
the previous classes.

\begin{lem}\label{arith}
At every level considered, $43$ has ramification index and residue
degree both equal to two. Thus $|\mathcal P_h|=4096\cdot2^h$ and
each prime has two descendants at the next level.
Contraction to the two fixed fields of $\sigma_{13}$ and $\sigma_{17}$
gives a bipartite graph with one edge per prime. Each component is
a copy of $K_{2,2}$.
\end{lem}
\begin{proof}
In $\Q_{43}$, $2$ is a nonsquare unit. The unit square classes are
represented by $1,2$ by reduction and Hensel lifting. The local
compositum is $\Q_{43}(\sqrt2,\sqrt{43})$. The first root gives
the unramified quadratic extension and the second is Eisenstein
over it. The decomposition group has order four, by the usual
completion formula \cite[Ch.~8]{Milne}. The local field stays fixed
when another root is adjoined, proving the splitting assertion.

The residues of $\sqrt{13}$ and $\sqrt{17}$ are respectively
$\pm20$ and $\pm19$ in $\F_{43}$. These two signs distinguish the
four primes $P_{ab}=\sigma_{13}^a\sigma_{17}^bP_{00}$ for
$a,b\in\{0,1\}$. Contracting to the first fixed field pairs the two
values of $a$, and contracting to the second pairs the two values of
$b$. Each contraction fibre is exactly the corresponding orbit of
order two. All four possible edges occur, and these exhaust the
component.
\end{proof}

An integral ideal divisor of $(43)$ assigns an exponent
$v_{ab}\in\{0,1,2\}$ to each edge. Put $x_{ab}=v_{ab}-1$ in
$\Tern$ and orient the edges from left to right. The flux and its
unitary character are
\begin{equation}\label{flux}
 q=Qx=x_{00}-x_{10}-x_{01}+x_{11},\qquad W=\omega^q .
\end{equation}
A change of vertex potentials adds $u_a-v_b'$ to $x_{ab}$.
These changes give exactly $\ker Q$. Indeed when $Qx=0$, take
$u_a=x_{a0}$ and $v'_b=x_{00}-x_{0b}$. Each flux has $27$ preimages.
We call functions of the fluxes gauge invariant. Either internal
sign change permutes the edges and sends $q$ to $-q$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
 \coordinate (A) at (0,2.3); \coordinate (B) at (2.5,2.3);
 \coordinate (C) at (2.5,0); \coordinate (D) at (0,0);
 \draw[->,very thick,sea,shorten >=3pt] (A)--node[above] {$+x_{00}$}(B);
 \draw[->,very thick,ink,shorten >=3pt] (C)--node[right] {$-x_{01}$}(B);
 \draw[->,very thick,sea,shorten >=3pt] (C)--node[below] {$+x_{11}$}(D);
 \draw[->,very thick,ink,shorten >=3pt] (A)--node[left] {$-x_{10}$}(D);
 \foreach \name/\side/\label in {A/above left/L_0,B/above right/R_0,C/below right/L_1,D/below left/R_1}
 {\fill[ink] (\name) circle (1.6pt) node[\side] {$\label$};}
 \node at (1.25,1.15) {$\omega^q$};
\end{scope}
\begin{scope}[shift={(8.2,2.25)}]
 \foreach \x/\y/\lab in {0/0/{i},-1.4/-1/{0},1.4/-1/{1},-2.1/-2.1/{00},-.7/-2.1/{01},.7/-2.1/{11},2.1/-2.1/{10}}
 {\coordinate (n\lab) at (\x,\y);}
 \draw[ink,thick] (n00)--(n0)--(ni)--(n1)--(n11) (n0)--(n01) (n1)--(n10);
 \draw[sea,dashed] (0,-.36)--(0,-2.5);
 \foreach \lab in {i,0,1,00,01,10,11}
 {\node[fill=white,inner sep=2pt] at (n\lab) {$\lab$};}
\end{scope}
\end{tikzpicture}
\caption{The coefficients in \eqref{flux} follow a clockwise traversal
from $L_0$. The arrows give the fixed edge orientations. At the right,
a root square has four descendants at height two. Reflection across the dashed line
exchanges $00$ with $10$ and $01$ with $11$.}
\label{fig:square}
\end{figure}

\subsection{Three fixed signs}
For $d=4641,24310,510510$, choose one of the two primes of
$\Q(\sqrt d)$ above $43$ as positive. The respective square roots
modulo $43$ can be taken to be $13,31,10$. Write $c(P)\in\{\pm1\}^3$
for the contraction signs. Their sign characters involve the following
radicands.
\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
$d$&Roots whose individual sign change reverses this coordinate\\
\midrule
$4641$&$3,7,13,17$\\
$24310$&$2,5,11,13,17$\\
$510510$&$2,3,5,7,11,13,17$\\
\bottomrule
\end{tabular}
\end{center}
The three binary incidence rows are independent. Indeed the first
two are distinct and nonzero and their sum omits $13,17$. Hence
the eight sign triples occur equally often, by transitivity and
the induced translations on signs. Both internal flips negate all
three coordinates. Choose $P_{00}$ in each root square with its first
sign positive. Then $c(P_{ab})=(-1)^{a+b}d_i$ on square $i$, with
$d_i$ one of the four columns
\begin{equation}\label{cols}
 d^{(1)}=(1,1,1),\quad d^{(2)}=(1,1,-1),\quad
 d^{(3)}=(1,-1,1),\quad d^{(4)}=(1,-1,-1).
\end{equation}
There are $m=256$ root squares of each type. Every three distinct
columns are independent over $\Tern$, since their determinants
are $\pm4$. Their relation in the indicated order has coefficients
$(1,-1,-1,1)$.

\begin{prop}\label{choice}
Among pairs of distinct individual roots to be forgotten, the unordered
pair $13,17$ is forced if one uses the same exponent convention and
orientation for every edge and requires every vertex potential to
preserve the condition $\sum_P c(P)x_P\ne0$.
\end{prop}
\begin{proof}
The all-zero configuration must remain in the complement, since
the changes are invertible and their inverses are allowed.
Varying one vertex potential forces the incident sign columns to
sum to zero. A singleton fibre is impossible. In a pair the two
columns must be opposite. Each forgotten root must therefore occur
in all three rows of the table. The common entries are exactly
$13,17$, and \eqref{flux} proves sufficiency.
\end{proof}

\subsubsection*{The sign comparison in Paper 44}
At height zero, replacing $510510$ by $21$ in the sign test of
Paper~44 \cite[Section 1]{Hao} leaves its scalar Laurent polynomial
unchanged. Each sign triple occurs $512$ times in both assignments,
so matching equal triples gives a permutation preserving the total
exponent and the selection. Yet the third row of the table now
contains only $3,7$. The first two rows intersect in $\{13,17\}$,
so no individual root flip reverses all three new signs. By the
necessity argument in Proposition~\ref{choice}, the modified sign
test admits no pair of the specified contractions preserving the
selection under all vertex changes. This comparison uses $21$ only
as a sign label.

\subsection{A common address and two involutions}
For $p=p_{14+j}$ choose $\delta_j\in\{0,1\}$ so that $2^{\delta_j}p$
is a square modulo $43$. The sign of the residue of
$\sqrt{2^{\delta_j}p}$ relative to a chosen root gives a bit $z_j$.
These bits are independent labels over each old prime since the new
sign flips act on them separately. They are unchanged by the two
internal flips. Thus squares at height $h$ are indexed by $(i,z)$
with $1\le i\le4m$, $z\in\{0,1\}^h$. Use descendants of the chosen
reference edges to retain the same orientation.

Set $M=2^h$ and define the total in $G=\Tern^3$ by
\begin{equation}\label{total}
 Y=D_h q=\sum_{i,z} d_i q_{i,z}=\sum_{P\in\mathcal P_h}c(P)x_P.
\end{equation}
The signs sum to zero on every square, so replacing $x_P$ by $v_P$
gives the same total. We use only these three coordinates, with
no implication about principality when $Y=0$.

For $h\ge j$ take $z_j=0$ as the positive side, and let $z^{(j)}$
denote the address with bit $j$ switched. The involutions
$\tau_j=\sigma_{p_{14+j}}$ and $\theta_j=\sigma_{13}\tau_j$ give
\[
 (\tau_j q)_{i,z}=q_{i,z^{(j)}},\qquad
 (\theta_j q)_{i,z}=-q_{i,z^{(j)}}.
\]
The latter also works with $\sigma_{17}$ in place of $\sigma_{13}$.
For functions of flux the two choices coincide. Their actions on
individual edges differ.

\section{What the exclusion of zero costs}\label{sec:static}

Let $\mu$ be uniform on all fluxes. It is the image of the uniform
law on integral ideal divisors, since the fibres all have the same
size. Define
\[
 \mu_*=\mu(\,\cdot\mid Y\ne0),\qquad \mu_0=\mu(\,\cdot\mid Y=0).
\]
Fix an address bit. Give the two halves their own totals $a,b$ in $G$,
using the original orientation. They are independent uniform variables
under $\mu$ because each half contains all four column types.
For exchange the aligned totals are $(a,b)$, and for signed exchange
they are $(a,-b)$.

\begin{prop}\label{weights}
Give $\mu$ a nonnegative density proportional to $w(Y)$, with $w$
nonzero. The exchange test holds exactly for constant $w$. The signed
exchange test holds exactly when all Fourier coefficients of $w$ on
$G$ are real and nonnegative.
\end{prop}
\begin{proof}
Every half-total has the same fibre size. In aligned coordinates the
joint matrix is obtained by repeating the rows and columns of the
label matrix and multiplying by a positive constant. Positivity is
equivalent to that of the label matrix, by summing a test over each
fibre and by using tests constant on fibres.

For exchange the matrix is $w(a+b)$. Positive semidefiniteness gives
$w(a+b)^2\le w(2a)w(2b)$. If $z$ maximizes $w$, take $b=z-a$.
Then $w(2a)=w(z)$ for every $a$, and doubling is invertible in $G$.
A constant weight works by independence. For signed exchange the
matrix is $w(a-b)$ in the aligned coordinates. Its eigenvectors are
the group characters and its eigenvalues are the unnormalized
Fourier coefficients $\sum_z w(z)\overline{\chi(z)}$.
\end{proof}

\begin{thm}\label{tv}
The law $\mu_*$ fails both tests. Among all laws satisfying signed
exchange positivity for a given bit, the smallest total variation
distance from $\mu_*$ is $1/27$. The same distance suffices for all
bits simultaneously. Furthermore no partition into two equal halves
of whole squares and no bijective alignment of their configuration
sets gives a positive test for $\mu_*$.
\end{thm}
\begin{proof}
For either alignment use $F=\one_{\{a=0\}}-1/27$. Both marginals
of the totals are uniform under $\mu_*$ and they cannot both vanish.
The reflection form is $-1/729$. For a general law passing the signed
test, let $K$ be the joint probability matrix of the aligned labels
$a,-b$. Since $K$ is positive semidefinite and the entries sum to one,
\[
 \Prob(Y=0)=\tr K\ge v^*Kv=\frac1{27},\qquad
 v=27^{-1/2}(1,\ldots,1)^{\mathsf T}.
\]
The event $Y=0$ witnesses the lower bound for
$\|\rho-\mu_*\|_{\TV}=\sup_E|\rho(E)-\mu_*(E)|$. The law $\mu$
passes every signed test by independence and has exactly this distance
from its conditioning $\mu_*$. Under $\mu_0$ the aligned labels
coincide and the same $F$ instead gives $26/729$.

For the last assertion, after rescaling, the matrix of allowed pairs
has entries zero or one. A row excludes at most one third of the
other half, since a nonempty half contains a nonzero column and its
total map has rank at least one. A positive semidefinite matrix
with a zero diagonal entry has a zero row, so every diagonal entry
would have to be one. The matrix would be a Gram matrix of unit
vectors. An entry one forces equality of the two vectors. Any two
rows have a common one because both have more than half their entries
equal to one. Thus every vector would coincide, whereas the all-zero
pair is forbidden in the original coordinates.
\end{proof}

The distance here concerns one time. Conditioning a process at a
single time leaves the choice of transition law open. We next give
two choices that retain the geometric bit reflections.

\section{Two consistent dynamics}\label{sec:dynamics}
Let $D=D_0$ be the matrix of root columns. For each pair of
descendant addresses $z,w$ of a common root, let $d(z,w)$ be their
common prefix length. Use each distinct unordered pair once.
Both processes include the jumps
\begin{equation}\label{pair}
 (q_{i,z},q_{i,w})\longmapsto(q_{i,z}+u,q_{i,w}-u)
 \quad\text{at rate}\quad
 R_{zw}=4^{\,2-h+d(z,w)} .
\end{equation}
All marks $u$ are independent uniform elements of $\Tern$, including
zero. Each specified event has its own independent Poisson clock.
We use stationary processes and write the semigroup as $\exp(-tL)$.

\subsection{The uniform process}
The process $\cU$ starts from $\mu$. In addition to \eqref{pair}
it adds $u$ to each individual $q_{i,z}$ at rate $4/M$.
At height one a single root gives precisely the process of
Section~\ref{sec:nine}.

\subsection{The neutral process}
The process $\cN$ starts from $\mu_0$. A nonzero single-coordinate move
would violate $Y=0$. We use root vectors in $\ker D$ of inclusion-minimal
nonempty support, up to multiplication by a nonzero scalar. They are
\begin{enumerate}
\item $e_i-e_l$ for a pair of roots of the same type,
\item a vector with entries $(1,-1,-1,1)$ on one root of each type
in the order of \eqref{cols}.
\end{enumerate}
Indeed a repeated column already gives a two-element dependence.
Among distinct types any three are independent, and the dependence
of all four is unique up to scalar. Write $v_S$ for the indicated
vector on such a support $S$. Each root belongs to
\[
 H_*=m-1+m^3=16\,777\,471
\]
supports, and there are $2m(m-1)+m^4=4\,295\,097\,856$ supports in
all. For each $S$ and each \emph{common} address $z$ use the jump
\begin{equation}\label{circuit}
 q_{\cdot,z}\longmapsto q_{\cdot,z}+u v_S
       \quad\text{at rate}\quad \frac4{M H_*}.
\end{equation}
The total rate of these events involving any given square is $4/M$.

\begin{prop}\label{compatible}
The two processes are reversible for their indicated laws. Each is
consistent under the projection
\begin{equation}\label{proj}
 (\pr q)_{i,z}=\frac{q_{i,z0}+q_{i,z1}}2
        \quad\text{in }\Tern ,
\end{equation}
including at the level of all finite time distributions.
\end{prop}
\begin{proof}
Division by two means multiplication by two in $\Tern$. Each event
averages over a subgroup of order three of the state group. This is
an orthogonal projection in the uniform measure on that group,
which proves stationarity and reversibility. For the neutral process
the group is $\ker D_h$.

The map \eqref{proj} is onto by duplicating each coarse coordinate,
and $D_{h+1}q=2D_h\pr q$. Thus the uniform laws, also on the neutral
subgroups, project to the corresponding uniform laws. A pair of
siblings updated by \eqref{pair} gives zero coarse increment.
For distinct parents there are four pairs of children, each at one
quarter of the parent rate. For a singleton or a common-address
support there are two child events at half the parent rate.
In every nontrivial projected event $u/2$ is uniform. Independent
Poisson superposition proves the assertion conditionally on every
initial state, hence also jointly in time.
\end{proof}

\section{Positivity of signed histories}\label{sec:paths}

\begin{thm}\label{history}
At every height $h\ge1$, both $\cU$ and $\cN$ satisfy \eqref{RP}
for the complete flux histories of each signed exchange $\theta_j$,
$1\le j\le h$. Both satisfy time reflection positivity. Ordinary
exchange $\tau_j$ fails for a two-time flux test at each such bit.
\end{thm}
\begin{proof}
For a fixed $j$, align the negative side by negating its fluxes and
switching bit $j$. Under $\mu$ the two initial halves are independent
and identically distributed. Under $\mu_0$ first choose the common
aligned total uniformly, then take the two halves independently and
uniformly in its fibre. Within-side jumps on the two sides have
identical laws after alignment and independent clocks. In particular
\eqref{circuit} lies wholly on one side.

For $z_j=w_j=0$ write $P_d(z,w)$ for the indicator of equality of the first $d$ bits,
with $P_0=1$. For a common root the crossing rate is
\begin{equation}\label{prefix}
 R_{z,w^{(j)}}=4^{\,2-h}
   \left(P_0+\sum_{d=1}^{j-1}(4^d-4^{d-1})P_d\right)(z,w).
\end{equation}
The common prefix ends by bit $j$, so the sum telescopes.
Each $P_d$ is a sum of all-ones blocks on equal prefixes. The
coefficients are nonnegative. At height two, in lexicographic order
on the positive side, the two crossing matrices are
\[
 j=1:\quad \begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
 j=2:\quad \begin{pmatrix}4&1\\1&4\end{pmatrix}.
\]
After alignment a crossing jump adds the \emph{same} $u$ on both sides.
For a block $B$ of coefficient $c$, run a clock at rate $c|B|^2$.
At each ring draw a common $u$ and, independently on each side,
a uniform location in $B$. Poisson splitting gives rate $c$ to
every ordered aligned pair. Superposition over the blocks recovers
\eqref{pair}.

Condition on the initial common label when present, the block clocks
and their marks on the observed time interval. Leave the two location
draws independent. With this information $\mathcal H$, the two aligned
histories are conditionally independent and identically distributed.
Consequently
\[
 \mathcal R_{\theta_j}(F)=
 \E\big|\E[F(X_+)\mid\mathcal H]\big|^2 .
\]
The construction works separately for every bit. It first applies
to an arbitrary finite time grid, starting at its earliest time.
Approximation by cylinders extends it to square-integrable functions
of the observed paths. For time reflection, conditional on the state
at the reflection time, reversibility makes the past in reverse
order and the future independent with the same law.

For ordinary exchange use $F=\imagpart(\omega^{\Delta q_{i,z}})$ over an
interval of length $t$, paired with the square at $z^{(j)}$.
Only their common difference jump contributes to first order.
It gives $-\sin^2(2\pi u/3)$ with mean $-1/2$. Thus the test is
$-R_{z,z^{(j)}}t/2+O(t^2)$ at fixed height, strictly negative for
small positive $t$.
\end{proof}

\begin{cor}\label{limit}
The signed tests hold for the inverse system generated by
\eqref{proj}. At bit $j$ the positive-side algebra is generated by
positive-side coordinates at heights $h\ge j$.
\end{cor}
\begin{proof}
At these heights projection preserves the halves and commutes with
the involution. Consistency gives the joint law on cylinder sets
by the extension theorem. A finite list of levels pulls back to its
finest level. Passing to $L^2$ limits gives the result since reflection
preserves the law. A coarser parent that averages over bit $j$ uses
both sides and is excluded from this half-space.
\end{proof}

\begin{prop}[An incompatible reflection test with the correct projection]\label{bad}
At height one, replace the common address in the neutral root moves
by an independent fair bit for each participating root. More precisely,
use a clock of rate $4/H_*$ per support, choose the bits at each ring
and keep the common mark $u$. Keep the difference jumps. The new law
is reversible and projects to the original neutral process at height
zero. The signed path reflection test fails.
\end{prop}
\begin{proof}
Each jump stays in $\ker D_1$ and is symmetric. The projected increment
of a support move is $uv_S/2$, irrespective of the bits. This proves
the first two statements.

Fix one root of each type. On a half consider the two events that
the support of the net increment during $[0,t]$ is exactly the
first three chosen roots, or exactly the fourth. Write $K$ for
the $2$ by $2$ matrix of joint event probabilities across the
aligned halves. One four-root jump with the prescribed bit pattern
and $u\ne0$ gives
\[
 K_{12}=K_{21}=\frac{4}{H_*}\frac1{16}\frac23\,t+O(t^2).
\]
The support pattern is insensitive to the alignment sign. The event
for $K_{11}$ requires six changed squares and hence at least two
jumps. Thus $K_{11}=O(t^2)$ and $K_{22}=O(t)$. The determinant is
$-t^2/(36H_*^2)+O(t^3)$, contradicting \eqref{RP}.
\end{proof}

\begin{rem}[Space and time together]\label{quadrant}
Let $F$ use only positive-side fluxes at nonnegative times.
Reflection of both time and space gives a nonnegative form for
$\cU$ and $\cN$. Indeed, conditional on the full state at zero, the
past and future are independent. By the state-independent increments
the future conditional mean is a function $f$ only of the positive
half at zero. Reversibility and invariance under $\theta_j$ give the
other conditional mean by applying $f$ to the aligned half. The
static signed test applies.

If both spatial halves at positive times are allowed, take
$F=\operatorname{Re}W_{i,z}(t)-\operatorname{Re}W_{i,z^{(j)}}(t)$.
This is odd under $\theta_j$. At time zero its simultaneous reflection
form is $-\E|F|^2<0$ because the two fluxes have full joint support.
In the neutral law the remaining columns still span $G$. Continuity
of the finite-state semigroup preserves negativity for small $t>0$.
\end{rem}

\section{The same gap for two different laws}\label{sec:gap}
For a frequency $\xi$ write
$\chi_\xi(q)=\omega^{\sum_{i,z}\xi_{i,z}q_{i,z}}$.
In $\cN$ frequencies are taken modulo $\operatorname{im} D_h^{\mathsf T}$.
Let
\[
 \Lambda(\xi)=\sum_i\sum_{\{z,w\}}R_{zw}
                 \one_{\{\xi_{i,z}\ne\xi_{i,w}\}},\qquad
 n(\eta)=\#\{S:\eta\cdot v_S\ne0\}.
\]
The pair sum runs over unordered distinct addresses. Each uniform
line average preserves a character or kills it, according as its
pairing with the line is zero or nonzero. Hence the eigenvalues
of $L$ are
\begin{equation}\label{energies}
 E_{\cU}(\xi)=\Lambda(\xi)+\frac4M|\supp\xi|,\qquad
 E_{\cN}(\xi)=\Lambda(\xi)+\frac4{M H_*}\sum_z n(\xi_{\cdot,z}).
\end{equation}

\begin{thm}\label{gap}
For either process the constants are the full zero eigenspace and
the smallest positive eigenvalue on flux functions is four at
every height. A nontrivial character of one terminal square has
eigenvalue $8-4/M$. A nontrivial character of one projected root
has eigenvalue four.
\end{thm}
\begin{proof}
If a root carries different frequencies at different addresses,
choose a smallest subtree where this occurs. Its two child subtrees
are constant with distinct values. If it has $2^\ell$ leaves,
its crossing pairs alone contribute
$2^{2\ell-2}4^{2-\ell}=4$ to $\Lambda$. Otherwise the frequency is
constant on the descendants of every root, say $\xi_{i,z}=\eta_i$.
This gives the assertion for $\cU$.

For $\cN$ suppose first that $\eta$ is nonconstant among the $m$
roots of a single type. There are at least $m-1$ unequal pairs
within that type. For every choice of the other three types, some
choice in the nonconstant type gives a nonzero four-term pairing.
This adds at least $m^3$ violating supports. Thus $n(\eta)\ge H_*$.
If each type is constant, either the four constants obey their
one relation and $\eta$ lies in the row space of $D$, or all $m^4$
four-term pairings are nonzero. In the latter case $m^4\ge H_*$.
In the former case the character on the neutral state group is
constant. A single nonzero root coefficient violates exactly $H_*$
supports, attaining equality. Projection to the root multiplies
its repeated coefficient by the unit $2^{-h}$, without changing
which pairings vanish.

For one terminal square the difference jumps contribute
$\sum_{\ell=1}^h 2^{\ell-1}4^{2-\ell}=8(1-1/M)$.
The remaining events contribute $4/M$ in either process.
\end{proof}

In the stationary inverse system the same gap follows on cylinder
functions and then on their $L^2$ closure. Indeed the projected
semigroups intertwine by Proposition~\ref{compatible}. They define
contractions on that closure, strongly continuous by density and
finite-level continuity. The norm on centered functions is at most
$\exp(-4t)$ and a root character attains it. Multiplying every rate
by a constant rescales the answer.

\begin{ex}[Two root increments]\label{linked}
In the neutral root process choose two roots $i,l$ of different types.
Let $\epsilon_i,\epsilon_l$ be their signs in the relation
$(1,-1,-1,1)$ and set $Z_i=\omega^{\epsilon_i(q_i(t)-q_i(0))}$,
with the analogous definition for $l$. The common rate is
$r=4m^2/H_*$ since $m^2$ four-root supports contain the pair.
At a common ring the two signed increments are equal. Their difference
vanishes and their sum is uniform. Each root has total rate four.
Consequently
\[
 \E Z_i=\E Z_l=\ee^{-4t},\qquad
 \E Z_i\overline{Z_l}=\ee^{-(8-2r)t},\qquad
 \E Z_i Z_l=\ee^{-(8-r)t}.
\]
Both joint moments exceed $\ee^{-8t}$ for $t>0$. In $\cU$ distinct
roots have independent histories. This difference persists under
projection from every finer level.
\end{ex}

\section{Reflection tests for edge histories}\label{sec:edge}

We now keep the four individual edge variables of each square.
All constructions in this section project to the uniform process
$\cU$. In particular they have the same law on all flux histories.
At an internal reflection $\sigma_{13}$, take the two edges with
$a=0$ as positive and the other two as negative. Put
\[
 z=x_{00}-x_{01},\qquad w=x_{10}-x_{11},\qquad q=z-w
\]
on each square. In this section $z,w$ denote half-edge differences,
and we spell out address labels when needed. The analogous cut for
$\sigma_{17}$ interchanges the two indices. Each half of a square
is a forest, so vertex potentials act transitively on the edge
configurations of that half. The following tests allow all
half-edge functions, including ones that change under vertex
potentials.

\subsection{Using the same edge in a paired jump}
At height one start with independent uniform edge labels. Realize
a single-square flux jump by choosing an edge uniformly and giving
it the increment with the required sign in \eqref{flux}. For each sibling jump choose one
of the four edge positions uniformly and independently of the mark.
Give the two corresponding edges opposite increments. Let $e,e'$ be distinct edges exchanged
by $\sigma_{13}$. In the positive square put
\[
 F=\one_{\{\Delta x_e\ne0\}}-\one_{\{\Delta x_{e'}\ne0\}}.
\]
The signed exchange of flux is the literal edge permutation
$\theta_1$ on the two squares. Either chosen edge participates in
a paired jump at rate one. A nonzero such jump gives product $-1$
because the two edge positions are interchanged. Single-square
jumps have zero product to first order. It follows that
\begin{equation}\label{badedge}
 \mathcal R_{\theta_1}(F)=-\tfrac43t+O(t^2).
\end{equation}
Thus positive flux histories can come from a failing edge test.

\subsection{A finite-rate lift}
In edge order $(00,10,01,11)$ put $s=(1,-1,-1,1)^{\mathsf T}$.
Since $s^{\mathsf T}s=4=1$ in $\Tern$, each configuration decomposes
uniquely as
\begin{equation}\label{kernel}
 x=sq+k,\qquad k\in\ker Q.
\end{equation}
Independently for each square, keep $k$ initially uniform and
refresh it uniformly at rate $4/M$, independently of the fluxes.

\begin{prop}\label{finite}
This lift is consistent under componentwise projection
\eqref{proj}. It is reflection positive on all edge histories for
both choices of the internal flip in a signed exchange. For the
internal cut $\sigma_{13}$ alone the two-time test can be negative.
\end{prop}
\begin{proof}
At either child refresh the parent kernel variable becomes uniform,
even conditional on both preceding child states. The child rates
add to the parent rate, and \eqref{kernel} commutes with projection.
An internal flip permutes the kernel and sends $s$ to $-s$. The
kernel histories are independent on the two sides and invariant
under that permutation. Adding them to the conditional construction
of Theorem~\ref{history} proves the signed exchange assertion.

For the internal cut, take two sibling squares $i,l$ of one root at
height one. Use
\[
 F=\imagpart(\omega^{\Delta z_i})\one_{\{\Delta z_l\ne0\}} .
\]
At a pure flux change $\Delta z=2\Delta q$ and
$\Delta w=-2\Delta q$. A single sibling event changes both squares
with opposite increments and gives mean product $-1/2$ after
the internal flip, including the zero mark. Its rate is four.
A single kernel refresh or a singleton flux event affects only
one square, so the reflection form is $-2t+O(t^2)$.
\end{proof}

\subsection{Uniform sampling in each observed fibre}
At every distinct observation time, draw fresh independent uniform
kernel variables in \eqref{kernel}. Equal times reuse the same draw.
The rule specifies consistent finite-dimensional distributions.

\begin{prop}\label{fresh}
The resulting edge variables pass both signed exchanges and both
internal cuts for every finite set of observation times. They project
consistently in height. At a fixed square they have no stochastically
continuous edge realization.
\end{prop}
\begin{proof}
The previous independence argument works for the signed exchanges,
and the average of two independent uniform kernel variables is uniform.
For the internal cut, collect all squares at the chosen times.
Write $p$ for the flux-history probability mass function on the
corresponding product of ternary groups. For given complete positive
and negative edge arrays the joint probability is
\[
 27^{-b}p(z-w),
\]
where $b$ is the number of square--time pairs. Each flux array has
exactly $27^b$ lifts and the chosen two halves determine it.
This matrix is obtained by repeating rows and columns of a difference
kernel.

All Fourier coefficients of $p$ are nonnegative. Indeed a product
of characters at ordered times factors into a character of the
initial value and characters of the successive independent increments,
by summing the frequencies from each time onward. The initial mean is
zero or one. A clock of rate $c$ contributing to an increment over
time $t$ gives a factor one or $\ee^{-ct}$ according as its uniform
line average preserves or kills the character. Fourier diagonalization
now proves the internal test. Interchanging the two edge indices
proves the other one.

Finally $k=x-sQx$ is itself observable from the edges. For every
two distinct times the probability that this variable differs is
$26/27$, even for arbitrarily small time separation. This prevents
stochastic continuity of the edge process.
\end{proof}

The tests use three different kinds of information. A half-total
already detects the excluded value. Flux increments detect the
choice of the field involution and the coordination of a jump.
Individual edges can distinguish lifts with the same complete
flux law. In the last lift the flux still evolves in continuous
time, while the additional edge variables are specified only by
their finite-dimensional laws.

\newpage
\section*{Reproducibility}
Run \texttt{python3 -IB anc/run.py} from the extracted source directory.
The program \texttt{clocks.py} computes the two readings and the
two-time test by exact enumeration. It also checks the sign
multiplicities and admissible flips in the comparison with Paper~44.
The program \texttt{verify\_squares.py} checks all principal minors
of both history matrices, finite prefix decompositions, reduced spectra
and the jump counterexamples. The log is in \texttt{anc/verification.txt}.
The all-height and path statements rely on the proofs above.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the example of two three-position clocks to illustrate the effect of reversing one orientation and requested the comparison with the arithmetic and reflection constructions in Papers 44 and 51.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof review, verification programs, computations and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}